\documentclass[11pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={A Log-Free Multiplicity Estimate for Drinfeld Quasi-Modular Forms},
  pdfauthor={Dakota Charles Baker},
  pdfsubject={Version 2, December 22, 2026},
  pdfkeywords={Drinfeld quasi-modular forms, multiplicity estimate, order of vanishing, Eisenstein series, reduction modulo a prime}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{bpconj}{Conjecture}
\newtheorem*{bpthm}{Theorem}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\Fq}{\mathbb{F}_q}
\newcommand{\Ci}{\mathbb{C}_\infty}
\newcommand{\ki}{k_\infty}
\newcommand{\eC}{e_C}
\newcommand{\pit}{\tilde{\pi}}
\newcommand{\p}{\mathfrak{p}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\bE}{\overline{E}}
\newcommand{\bg}{\overline{g}}
\newcommand{\bh}{\overline{h}}
\newcommand{\bx}{\overline{x}}
\newcommand{\by}{\overline{y}}
\newcommand{\bG}{\overline{G}}
\newcommand{\bH}{\overline{H}}
\newcommand{\bth}{\overline{\theta}}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\Res}{Res}

\DeclareMathOperator{\hgt}{ht}

\title[A log-free multiplicity estimate]{A Log-Free Multiplicity Estimate
for Drinfeld Quasi-Modular Forms}

\author{Dakota Charles Baker}
\email{dcb@dakotacharlesbaker.com}
\date{Version 2, December 22, 2026}


\begin{document}

\begin{abstract}
Let $A=\Fq[\theta]$ and let $E$, $g$, $h$ be the generators, in Gekeler's
normalization, of the algebra of Drinfeld quasi-modular forms for
$\mathrm{GL}_2(A)$, with $u$ the parameter at the cusp.  We prove that every
nonzero Drinfeld quasi-modular form $f$ of weight $w>0$ and depth $\ell$
satisfies
\[
  \nu_\infty(f)\le(2q-1)(\ell+1)(w-\ell),
\]
where $\nu_\infty(f)$ is the order of vanishing of $f$ at infinity.  For
$\ell\ge1$ this implies the bound conjectured by Bosser and Pellarin, with
$c(q)=2(2q-1)$; they proved that bound up to a factor
$\max\{1,\log_q(w-\ell)\}$.  We also prove a multiplicity
estimate in which the cusp parameter is an additional variable: there is a
constant $C_q$, depending only on $q$, such that for every nonzero polynomial
$P$ over $\Ci$ of degree at most $M$ in $U$ and of total degree at most $D$
in $X_1,X_2,X_3$, the order at $u=0$ of $P(u,E,g,h)$ is at most
$C_q(M+1)(D+1)^3$.  Both proofs reduce modulo a single prime of $A$, of
degree about $\log_q w$ (respectively $\log_q D$).  By Gekeler's congruence
for the normalized Eisenstein series, the reduction of $Eg/h$ is then a
rational function, of explicitly bounded degree, of the reduction of
$\Delta/g^{q+1}$.  For the second estimate, the degree-$\theta$ isogeny
correspondence and a resultant computation in a function field over the
residue field control the cusp parameter.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Let $q$ be a power of a prime $p$, let $A=\Fq[\theta]$, and let $\Ci$ be the
completion of an algebraic closure of $\ki=\Fq((1/\theta))$.  Gekeler
\cite[Theorem~(5.13)]{Gek88} described the algebra of Drinfeld modular forms for
$\mathrm{GL}_2(A)$ on the Drinfeld upper half-plane $\Omega=\Ci\setminus\ki$:
it is the polynomial algebra $\Ci[g,h]$, and he introduced the false
Eisenstein series $E$ \cite[(8.2), (8.4)]{Gek88}, of weight $2$, which is
not modular.  Bosser and
Pellarin \cite[Definition~2.1]{BP08} defined Drinfeld quasi-modular forms; the
algebra they form is $\Ci[E,g,h]$, with $E$, $g$, $h$ algebraically independent
over $\Ci$ \cite[Theorem~1]{BP08} (independence also follows from
Theorem~\ref{thm:U} below with $M=0$).
A quasi-modular form $f$ has a weight $w$ and a depth $\ell$, its degree in
$E$, and an expansion in the parameter $u=u(z)=1/\eC(\pit z)$ at the cusp.
We write $\nu_\infty(f)$ for its order of vanishing there.  Section~\ref{sec:prelim}
recalls the precise definitions.

In \cite{BP11}, Bosser and Pellarin stated the following conjecture.

\begin{bpconj}[{Bosser--Pellarin \cite[Conjecture~1.1]{BP11}}]
There exists a real number $c(q)>0$ such that, for every nonzero
quasi-modular form $f$ of weight $w$ and depth $\ell\ge1$,
\[
  \nu_\infty(f)\le c(q)\,\ell\,(w-\ell).
\]
\end{bpconj}

They proved it up to a logarithmic factor.

\begin{bpthm}[{Bosser--Pellarin \cite[Theorem~1.2]{BP11}}]
There exists a real number $c(q)>0$ such that every nonzero quasi-modular
form $f$ of weight $w$ and depth $\ell\ge1$ satisfies
$\nu_\infty(f)\le c(q)\,\ell\,(w-\ell)\max\{1,\log_q(w-\ell)\}$.  Moreover,
one can take $c(q)=252\,q\,(q^2-1)$.
\end{bpthm}

An earlier bound of Pellarin has the shape
$c(q)\,\ell^2 w\max\{1,\log_q w\}$ \cite[(2)]{BP11}: it is
\cite[Theorem, (9)]{Pel14v1}, in the first preprint version of
\cite{Pel14}; the final preprint version, arXiv:0907.4507v3, proves
$\nu_\infty(f)\le16q^3(3+2q)^2\ell w$ for $w$ large in terms of $\ell$
\cite[Theorem~1, (3), (4)]{Pel14}.  Since this range forces $w\ge2\ell$, and
$w\ge2\ell$ gives $\ell w\le2\ell(w-\ell)$, this is the conjectured bound, with
$c(q)=32q^3(3+2q)^2$, for all
$w\ge4\ell\bigl(2q(q+2)(3+2q)\ell+3(q^2+1)\bigr)^{3/2}$ \cite[(3), (4)]{Pel14},
a range of the form $w>c_0(q)\ell^{5/2}$, as Bosser and Pellarin note
\cite[\S1, after (2)]{BP11}.

Our main result removes the logarithm for all weights and depths.

\begin{theorem}\label{thm:main}
Let $f$ be a nonzero Drinfeld quasi-modular form of weight $w>0$ and depth
$\ell$, of a single type or a sum of forms of different types.  Then
\[
  \nu_\infty(f)\le(2q-1)(\ell+1)(w-\ell).
\]
\end{theorem}

Precisely: if $P\in\Ci[X_1,X_2,X_3]$ is a nonzero polynomial, isobaric of
weight $w>0$ for the weights $(2,q-1,q+1)$ and of degree $\ell$ in $X_1$,
then $f=P(E,g,h)$ is nonzero and satisfies the bound.  The theorem includes
depth $0$, where $f$ is a modular form and the bound reads
$\nu_\infty(f)\le(2q-1)w$.  We make no claim about the optimality of the
constant $2q-1$.  For $\ell\ge1$ we have $\ell+1\le2\ell$, which gives the
following corollary.

\begin{corollary}\label{cor:BP}
The conjecture of Bosser and Pellarin holds with $c(q)=2(2q-1)$: every
nonzero quasi-modular form $f$ of weight $w$ and depth $\ell\ge1$ satisfies
$\nu_\infty(f)\le2(2q-1)\,\ell\,(w-\ell)$.
\end{corollary}

The second result treats the cusp parameter as an independent variable.

\begin{theorem}\label{thm:U}
There is a constant $C_q>0$, depending only on $q$, with the following
property.  Let $M,D\ge0$ be integers and let
$P\in\Ci[U,X_1,X_2,X_3]$ be a nonzero polynomial with $\deg_U P\le M$ and
of total degree at most $D$ in $X_1,X_2,X_3$.  Then $P(u,E,g,h)\ne0$, and
\[
  \ord_{u=0}P(u,E,g,h)\le C_q\,(M+1)(D+1)^3 .
\]
One can take $C_q=c_q(c'_q+1)$, where $c_q=(q+1)(q^2-1)+2q$ and
$c'_q=2(q+1)(q+2)(q^2+2)$.
\end{theorem}

\subsection*{The method}
The proofs use no deformation, and the only differential input is
Gekeler's first-order system \eqref{eq:diff}, which Lemma~\ref{lem:gx}(b) and
Proposition~\ref{prop:rational} use to express $y$ modulo $\p$.  We reduce the
$u$-expansions, which have coefficients in $A$ by Gekeler \cite{Gek88},
modulo one monic irreducible $\p\in A$, of degree $d$ chosen once as a
function of the weight (for Theorem~\ref{thm:main}) or of $D$ (for
Theorem~\ref{thm:U}).  Gekeler's congruence $g_d\equiv1\pmod{\p}$ for the
normalized Eisenstein series $g_d$ \cite[Cor.~6.12]{Gek88} has a
consequence that we exploit, which in the form $E\equiv-\partial(g_d)\pmod{\p}$
is due to Vincent \cite[Theorem~1.1]{Vin10}: modulo $\p$, the series $y=Eg/h$ becomes a
rational function $-H_d(x)/G_d(x)$ of $x=\Delta/g^{q+1}$, where $G_d$ and
$H_d$ are explicit continuants of degree at most $b_d$, a number of size
about $q^{d-2}$.  A form of weight $w$ and depth $\ell$ of a fixed type is
$h^b g^e Q(x,y)$ with $\deg_Y Q\le\ell$ and $\deg_X Q\le R=\lfloor
w/(2(q-1))\rfloor$.  After multiplication by $G_d^\ell$ its reduction
becomes a polynomial in $x$ of degree at most $R+\ell b_d$.  This polynomial
is nonzero as soon as $b_d>R$, because $G_dY+H_d$ then has larger
$X$-degree than $Q$.  Depth enters once, through the exponent $\ell$, and
the least admissible $d$ has $b_d\le qR+1$; this gives the bound with no
logarithm.  A full-rank minor of the reduced coefficient matrix lifts to
$\Ci$, which handles arbitrary coefficients.

For Theorem~\ref{thm:U}, reduction makes the field generated by $E$, $g$,
$h$ a function field $K$ of one variable over the algebraic closure $F$ of
$A/\p$.  The substitution $z\mapsto\theta z$ acts on $u$-expansions by an
endomorphism $\sigma$ that multiplies the $u$-adic valuation by $q$.  The
degree-$\theta$ isogeny shows that the two projections of the corresponding
correspondence have equal degree, so $\sigma$ preserves normalized heights.
The Carlitz polynomial $C_\theta(Z)=\theta Z+Z^q$, which satisfies
$\sigma(u^{-1})=C_\theta(u^{-1})$, multiplies heights by $q$.  Together,
these two facts make an irreducible factor of $Z^MP(Z^{-1},E,g,h)$ coprime
to its transform, and the resulting nonzero resultant bounds the order.

\subsection*{Organization}
Section~\ref{sec:prelim} fixes notation and recalls the inputs from
\cite{Gek88}.  Section~\ref{sec:cont} introduces the continuants and proves
that $y$ is rational in $x$ modulo $\p$.  Section~\ref{sec:main} proves
Theorem~\ref{thm:main} and Corollary~\ref{cor:BP}, and
Section~\ref{sec:U} proves Theorem~\ref{thm:U}.  Section~\ref{sec:related}
discusses related work.

\subsection*{Version 2}
This version writes out the proofs of the standard facts used in
Section~\ref{sec:U}, namely the fundamental equality for function fields
and the factorization of the lattice exponential under the
degree-$\theta$ isogeny, and gives exact references for the results
cited; the comparison with Pellarin's earlier bounds is made precise.  The
hypothesis and conclusion of Lemma~\ref{lem:lift} are now stated for
coefficients not all zero, which is how the lemma is proved and used, and
Theorem~\ref{thm:U} now states the explicit constant obtained in its proof.
No other statement is changed; the abstract now says that the main theorem
implies the conjectured bound, with $c(q)=2(2q-1)$, and that the resultant
computation takes place in a function field over the residue field.

\section{Preliminaries}\label{sec:prelim}

\subsection{Notation}
Let $k=\Fq(\theta)$, and let $\tau$ denote the $q$-th power map.  For
$i\ge1$ put $[i]=\theta^{q^i}-\theta\in A$.  Recall that $[i]$ is the
product of the monic irreducible polynomials in $A$ whose degree divides $i$
\cite[(4.2)]{Gek88}; see also \cite[Ch.~3, \S2]{LN97}.
In particular, if $\p\in A$ is monic irreducible of degree $d$, then
$\p\mid[d]$, and $\p\nmid[j]$ for $1\le j\le d-1$.  Moreover a monic
irreducible $\p$ of degree $d$ exists for every $d\ge1$: otherwise $[d]$,
which has degree $q^d$ and is squarefree, would divide
$\prod_{e\mid d,\,e<d}[e]$, whose degree is at most
$\sum_{e=1}^{\lfloor d/2\rfloor}q^e<q^d$.

The Carlitz module is $C_\theta=\theta+\tau$; its exponential $\eC$ has
kernel $\pit A$ for a fixed $\pit\in\Ci$, and $\eC(\theta x)=C_\theta(\eC(x))$
\cite[(2.2), (2.3), (4.1)]{Gek88}; see also \cite[\S2.1]{BP11}.
For $z\in\Omega$ let $\Lambda_z=\pit(Az+A)$, a lattice of rank two, and let
$\phi^{(z)}$ be the Drinfeld module attached to it, so that
\[
  \phi^{(z)}_\theta=\theta+g(z)\tau+\Delta(z)\tau^2 .
\]
This defines $g$ and $\Delta$ in Gekeler's normalization \cite[\S6]{Gek88}.
The cusp parameter is $u(z)=1/\eC(\pit z)$.  For a monic $a\in A$ put
$u_a(z)=u(az)=1/C_a(1/u(z))$; then $u_a=u^{q^{\deg a}}/f_a(u)$ with
$f_a\in A[u]$ and $f_a(0)=1$ \cite[(4.6), (6.2)]{Gek88}.

For a ring $B$ we write $\nu$ for the $u$-adic valuation on $B((u))$, with
$\nu(0)=+\infty$, and for a series $f$ we put $\nu_\infty(f)=\nu(f)$
whenever $f$ is a quasi-modular form.  We use the derivation
\[
  \cD=u^2\frac{d}{du}
\]
of $B((u))$.  It acts coefficientwise, so it commutes with every ring
homomorphism $B\to B'$ applied to coefficients.  In characteristic $p$ it
satisfies $\cD(s^{p})=0$ for every $s$, because
$\cD(s^p)=ps^{p-1}\cD s$.

\subsection{The generators and their expansions}
Let $E$ be Gekeler's false Eisenstein series and let $h$ be his Poincar\'e
series of weight $q+1$ and type $1$, normalized so that $h^{q-1}=-\Delta$
\cite[(5.13), Thm.~9.1, p.~688]{Gek88}.
Their $u$-expansions are
\begin{equation}\label{eq:expansions}
  E=\sum_{a\ \mathrm{monic}}a\,u_a,\qquad
  g=1-[1]\sum_{a\ \mathrm{monic}}u_a^{q-1},\qquad
  h=-u\prod_{a\ \mathrm{monic}}f_a(u)^{q^2-1},
\end{equation}
and they have all their coefficients in $A$:
\begin{equation}\label{eq:integral}
  E\in u+u^2A[[u]],\qquad g\in 1+uA[[u]],\qquad h\in -u+u^2A[[u]],
\end{equation}
with, more precisely,
\begin{equation}\label{eq:types}
  E,\ h\in u\,A[[u^{q-1}]],\qquad g\in A[[u^{q-1}]].
\end{equation}
These facts are due to Gekeler \cite[(6.2), Prop.~6.7(i), Prop.~6.9(ii),
Cor.~9.2]{Gek88}; see also the summary in \cite[\S2.1]{BP11}.
Consequently $\Delta=-h^{q-1}\in A[[u]]$, the series $g$ is a unit of
$A[[u]]$, and $h/u$ is a unit of $A[[u]]$.  We put
\begin{equation}\label{eq:xy}
  x=\frac{\Delta}{g^{q+1}}=-\frac{h^{q-1}}{g^{q+1}},\qquad
  y=\frac{Eg}{h}.
\end{equation}
By \eqref{eq:integral} both lie in $A[[u]]$, with $\nu(x)=q-1$, the leading
coefficient of $x$ being $-1$, and $y\in-1+uA[[u]]$.  By \eqref{eq:types},
$x$ and $y$ lie in $A[[u^{q-1}]]$.

The forms $E$, $g$, $h$ have weights $2$, $q-1$, $q+1$ and types $1$, $0$,
$1$ \cite[(5.10), (5.13), (8.4)]{Gek88}, \cite[(11)]{BP08}; see also
\cite[\S2.1]{BP11}.
A monomial $E^ig^jh^k$ has weight $2i+(q-1)j+(q+1)k$ and type
$i+k\bmod(q-1)$.  By \eqref{eq:types},
\begin{equation}\label{eq:typesupport}
  E^ig^jh^k\in u^{\,i+k}A[[u^{q-1}]],
\end{equation}
so the $u$-exponents occurring in a monomial of type $b$ all lie in the
class $b\bmod(q-1)$.

\subsection{Quasi-modular forms}
A polynomial $P\in\Ci[X_1,X_2,X_3]$ is \emph{isobaric of weight $w$} if
every monomial $X_1^iX_2^jX_3^k$ occurring in it satisfies
$2i+(q-1)j+(q+1)k=w$, and \emph{of type $b$} if every such monomial has
$i+k\equiv b\pmod{q-1}$.  By \cite[Definition~2.1 and Theorem~1]{BP08}
(see also \cite[\S2.1, (5)]{BP11}), the
Drinfeld quasi-modular forms of weight $w$, type $m$ and depth at most
$\ell$ are exactly the functions $P(E,g,h)$ with $P$ isobaric of weight $w$
and of type $m$ and $\deg_{X_1}P\le\ell$.  Since $E$, $g$, $h$ are
algebraically independent over $\Ci$ \cite[Theorem~1]{BP08}, the polynomial $P$ is determined by
the form, and the depth of $P(E,g,h)$ is $\deg_{X_1}P$.
In this paper a quasi-modular form of weight $w$ and depth $\ell$ means a
function $P(E,g,h)$ with $P$ isobaric of weight $w$ and $\deg_{X_1}P=\ell$,
of any type or a sum of several types.  For such a $P$ we have
$2\ell\le w$.

\subsection{Differential identities}
Gekeler's derivation $\Theta=\pit^{-1}\,d/dz$ satisfies $\Theta=-\cD$ on
$u$-expansions, because $du/dz=-\pit u^2$ (as $\eC'=1$ \cite[(2.2)]{Gek88}).  The operator
$\partial_k=\Theta+kE$ maps forms of weight $k$ to forms of weight $k+2$,
and $\partial_{q-1}g=h$, $\partial_{q+1}h=0$ \cite[(8.5), Prop.~8.8, Thm.~9.1]{Gek88}.
Since $q-1=-1$ and $q+1=1$ in $A$, this gives
\begin{equation}\label{eq:diff}
  \cD g=-Eg-h,\qquad \cD h=Eh,\qquad \cD\Delta=-E\Delta ;
\end{equation}
the third identity follows from the second, since
$\cD\Delta=-(q-1)h^{q-2}\cD h=Eh^{q-1}=-E\Delta$.

\subsection{Gekeler's congruence}
Define series $g_i\in A[[u]]$ by
\begin{equation}\label{eq:gi}
  g_0=1,\qquad g_1=g,\qquad
  g_i=g_{i-1}\,g^{q^{i-1}}-[i-1]\,g_{i-2}\,\Delta^{q^{i-2}}\quad(i\ge2).
\end{equation}
These are Gekeler's normalized Eisenstein series $g_i$ of weight $q^i-1$:
\eqref{eq:gi} is the recursion \cite[Prop.~6.9(iii)]{Gek88}.

\begin{lemma}[{Gekeler \cite[Cor.~6.12]{Gek88}}]\label{lem:gek}
For every $d\ge1$ one has $g_d\equiv1\pmod{[d]}$ coefficientwise.  In
particular, $g_d\equiv1\pmod{\p}$ for every monic irreducible $\p\in A$ of
degree $d$.
\end{lemma}

In terms of the Hasse invariant, Gekeler shows that the Hasse invariant of
the Tate--Drinfeld module reduces to $1$ modulo $\p$
\cite[Thm.~11.5]{Gek88}.

\subsection{Lifting from a residue field}
The following device lets us prove estimates for arbitrary coefficients in
$\Ci$ by working modulo a prime.

\begin{lemma}\label{lem:lift}
Let $s_1,\dots,s_n\in A[[u]]$, let $\p\in A$ be monic irreducible, let $F$ be
an algebraic closure of $A/\p$, and write $\overline{s}_j\in F[[u]]$ for the
reduction of $s_j$.  Let $N\ge0$.  If, for every $(c_j)\in F^n\setminus\{0\}$,
the series $\sum_jc_j\overline{s}_j$ has $u$-adic order at most $N$, then,
for every $(c_j)\in\Ci^n\setminus\{0\}$, the series $\sum_jc_js_j$ has
$u$-adic order at most $N$; in particular it is nonzero.
\end{lemma}

\begin{proof}
Let $S\in A^{(N+1)\times n}$ be the matrix whose $(m,j)$ entry is the
coefficient of $u^m$ in $s_j$, for $0\le m\le N$.  The hypothesis says that
the reduction $\overline{S}$ has trivial kernel on $F^n$, so $\overline{S}$
has rank $n$ over $F$, hence over $A/\p$.  Some $n\times n$ minor $\mu\in A$
of $S$ therefore satisfies $\mu\notin\p$; in particular $\mu\neq0$ in
$A\subset\Ci$.  So $S$ has trivial kernel on $\Ci^n$, which is the
conclusion.
\end{proof}

\section{The residual continuants}\label{sec:cont}

\subsection{Two sequences of integers}
For $i\ge0$ put $a_i=(q^i-1)/(q-1)=1+q+\dots+q^{i-1}$, and define $b_i$ by
\[
  b_0=b_1=0,\qquad b_i=q^{i-2}+b_{i-2}\quad(i\ge2).
\]
Thus $b_i$ is the sum of the powers $q^m$ with $0\le m\le i-2$ and
$m\equiv i\pmod 2$: $b_2=1$, $b_3=q$, $b_4=q^2+1$, and so on.

\begin{lemma}\label{lem:ab}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item $a_i=(q+1)b_i+\epsilon_i$ with $\epsilon_i\in\{0,1\}$, for all $i\ge0$;
  in particular $b_i=\lfloor a_i/(q+1)\rfloor$.
\item $b_{i-1}<q^{i-2}\le b_i$ for $i\ge2$; in particular
  $0=b_1<b_2<b_3<\cdots$.
\item $b_i\le q\,b_{i-1}+1$ for $i\ge1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For $i=0,1$ we have $a_0=0$, $a_1=1$.  For $i\ge2$,
$a_i=q^{i-1}+q^{i-2}+a_{i-2}=(q+1)q^{i-2}+a_{i-2}$, and induction gives
$a_i=(q+1)b_i+\epsilon_{i-2}$, so $\epsilon_i=\epsilon_{i-2}$.
(b) $b_i\ge q^{i-2}$ by definition, and
$b_{i-1}\le\sum_{m=0}^{i-3}q^m=(q^{i-2}-1)/(q-1)<q^{i-2}$.
(c) For $i=1,2$ this reads $0\le1$ and $1\le1$.  For $i\ge3$,
$b_i-qb_{i-1}=q^{i-2}+b_{i-2}-q^{i-2}-qb_{i-3}=b_{i-2}-qb_{i-3}$, so by
induction $b_i-qb_{i-1}\in\{0,1\}$.
\end{proof}

\subsection{The continuants}
In $A[X]$ define two sequences by the same recurrence:
\begin{equation}\label{eq:cont}
  G_0=G_1=1,\quad H_0=0,\quad H_1=1,\qquad
  B_i=B_{i-1}-[i-1]\,X^{q^{i-2}}B_{i-2}\quad(i\ge2,\ B\in\{G,H\}).
\end{equation}

\begin{lemma}\label{lem:contA}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item $G_i(0)=1$ for $i\ge0$ and $H_i(0)=1$ for $i\ge1$.
\item For every $i\ge0$, $\deg G_i=b_i$, with leading coefficient $c_i$
  given by $c_0=c_1=1$ and $c_i=-[i-1]c_{i-2}$; and $\deg H_i\le b_i$.
\item $G_iH_{i-1}-H_iG_{i-1}=-[1][2]\cdots[i-1]\,X^{a_{i-1}}$ for $i\ge1$.
\item $H_i=G_i-XG_i'$ for $i\ge1$, where $'$ is $d/dX$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For $i\ge2$ the second term of \eqref{eq:cont} vanishes at $X=0$, so
$B_i(0)=B_{i-1}(0)$.

(b) For $i\le1$ this is clear.  For $i\ge2$, by induction the second term of
\eqref{eq:cont} has degree $q^{i-2}+b_{i-2}=b_i$ and leading coefficient
$-[i-1]c_{i-2}\neq0$, while $\deg G_{i-1}=b_{i-1}<q^{i-2}\le b_i$ by
Lemma~\ref{lem:ab}(b).  The bound for $H_i$ follows in the same way:
$\deg H_i\le\max(b_{i-1},q^{i-2}+b_{i-2})=b_i$.

(c) Write $W_i=G_iH_{i-1}-H_iG_{i-1}$.  Then $W_1=-1$, and for $i\ge2$,
substituting \eqref{eq:cont},
$W_i=[i-1]X^{q^{i-2}}\bigl(G_{i-1}H_{i-2}-H_{i-1}G_{i-2}\bigr)
=[i-1]X^{q^{i-2}}W_{i-1}$.  Since $a_{i-2}+q^{i-2}=a_{i-1}$, induction
gives (c).

(d) For $i=1$: $G_1-XG_1'=1=H_1$.  For $i=2$: $G_2=1-[1]X$, and
$G_2-XG_2'=1=H_2$.  For $i\ge3$ the exponent $q^{i-2}$ is divisible by $p$,
so $(X^{q^{i-2}})'=0$ and
$G_i'=G_{i-1}'-[i-1]X^{q^{i-2}}G_{i-2}'$.  Hence
$G_i-XG_i'=(G_{i-1}-XG_{i-1}')-[i-1]X^{q^{i-2}}(G_{i-2}-XG_{i-2}')
=H_{i-1}-[i-1]X^{q^{i-2}}H_{i-2}=H_i$, by induction, since $i-1,i-2\ge1$.
\end{proof}

The identity (d) fails for $i=0$, where $G_0-XG_0'=1\neq H_0$; this is why
the induction starts at $i=1$ and $i=2$.

\subsection{The Eisenstein series in terms of \texorpdfstring{$x$}{x}}

\begin{lemma}\label{lem:gx}
In $A[[u]]$ one has, with $x$ and $y$ as in \eqref{eq:xy},
\begin{enumerate}[label=(\alph*)]
\item $g_i=g^{a_i}\,G_i(x)$ for every $i\ge0$;
\item $\cD g_i=-E\,g_i-h\,g^{a_i-1}H_i(x)$ for every $i\ge1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) This holds for $i=0,1$.  For $i\ge2$, insert the induction hypothesis
into \eqref{eq:gi} and use $\Delta^{q^{i-2}}=x^{q^{i-2}}g^{(q+1)q^{i-2}}$:
\[
  g_i=g^{a_{i-1}+q^{i-1}}G_{i-1}(x)
     -[i-1]\,g^{a_{i-2}+(q+1)q^{i-2}}x^{q^{i-2}}G_{i-2}(x)
     =g^{a_i}G_i(x),
\]
because $a_{i-1}+q^{i-1}=a_i=a_{i-2}+(q+1)q^{i-2}$.

(b) For $i=1$ this is the first identity of \eqref{eq:diff}, since
$a_1=1$ and $H_1=1$.  For $i=2$, $g_2=g^{q+1}-[1]\Delta$, and $\cD(g^q)=0$,
so by \eqref{eq:diff}
\[
  \cD g_2=g^q(-Eg-h)+[1]E\Delta=-E\,g_2-h\,g^{q}
  =-E\,g_2-h\,g^{a_2-1}H_2(x).
\]
For $i\ge3$, the exponents $q^{i-1}$ and $q^{i-2}$ are positive powers of
$p$, so $\cD$ kills $g^{q^{i-1}}$ and $\Delta^{q^{i-2}}$, and
\[
  \cD g_i=g^{q^{i-1}}\cD g_{i-1}-[i-1]\Delta^{q^{i-2}}\cD g_{i-2}.
\]
Insert the induction hypothesis for $i-1$ and $i-2$ (both $\ge1$).  The
terms in $E$ give $-Eg_i$.  The terms in $h$ give
\[
  -h\bigl(g^{a_{i-1}-1+q^{i-1}}H_{i-1}(x)
   -[i-1]\,x^{q^{i-2}}g^{(q+1)q^{i-2}+a_{i-2}-1}H_{i-2}(x)\bigr)
  =-h\,g^{a_i-1}H_i(x). \qedhere
\]
\end{proof}

\subsection{Reduction modulo one prime}
Fix a monic irreducible $\p\in A$ of degree $d\ge1$, let $F$ be an algebraic
closure of $A/\p$, and denote by a bar the reduction $A[[u]]\to F[[u]]$ and
$A[X]\to F[X]$.  We write $\bth$ for the image of $\theta$.

\begin{proposition}\label{prop:rational}
In $F[[u]]$ one has
\[
  \bg^{\,a_d}\,\bG_d(\bx)=1,\qquad \by=-\frac{\bH_d(\bx)}{\bG_d(\bx)} .
\]
Here $\bG_d(\bx)$ is a unit of $F[[u]]$, because $\bG_d(0)=1$ and
$\nu(\bx)>0$.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:gek}, $\overline{g_d}=1$.  Reducing
Lemma~\ref{lem:gx}(a) gives the first identity.  Since $\cD$ commutes with
reduction, $\cD\overline{g_d}=0$, and reducing Lemma~\ref{lem:gx}(b) gives
$0=-\bE-\bh\,\bg^{\,a_d-1}\bH_d(\bx)$.  Multiply by $\bg/\bh$ (recall that
$\bh\neq0$ by \eqref{eq:integral}) and use the first identity:
$\by=\bE\bg/\bh=-\bg^{\,a_d}\bH_d(\bx)=-\bH_d(\bx)/\bG_d(\bx)$.
\end{proof}

Since $q^d-1=-1$ in $A$, Gekeler's operator $\partial_k=\Theta+kE$ with
$k=q^d-1$ is $\partial=\Theta-E=-\cD-E$, and Lemma~\ref{lem:gx}(b) gives
$\partial g_d=h\,g^{a_d-1}H_d(x)$.  So the identity
$\bE=-\bh\,\bg^{\,a_d-1}\bH_d(\bx)$ in the proof above is the congruence
$E\equiv-\partial(g_d)\pmod{\p}$ of Vincent \cite[Theorem~1.1]{Vin10}.

\begin{lemma}\label{lem:contF}
Assume $d\ge2$.  Then in $F[X]$:
\begin{enumerate}[label=(\alph*)]
\item $\deg\bG_d=b_d\ge1$, $\deg\bH_d\le b_d$, and
  $\bG_d(0)=\bH_d(0)=1$;
\item $\gcd(\bG_d,\bH_d)=1$, and $\bG_d$ is square-free;
\item if $Q\in F[X,Y]$ satisfies $Q(X,-\bH_d/\bG_d)=0$ in $F(X)$ and
  $\deg_XQ<b_d$, then $Q=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The leading coefficient $c_d$ of $G_d$ is, up to sign, a product of
$[j]$ with $1\le j\le d-1$; none of these lies in $\p$, so $\bar c_d\neq0$.
The rest follows from Lemma~\ref{lem:contA}(a),(b) and
Lemma~\ref{lem:ab}(b).

(b) By Lemma~\ref{lem:contA}(c), a common factor of $\bG_d$ and $\bH_d$
divides $\overline{[1]\cdots[d-1]}\,X^{a_{d-1}}$, a nonzero constant times a
power of $X$; since $\bG_d(0)=1$, there is none.  If $\pi^2\mid\bG_d$ for
some irreducible $\pi$, then $\pi\mid\bG_d'$, so $\pi$ divides
$\bG_d-X\bG_d'=\bH_d$ by Lemma~\ref{lem:contA}(d), which is impossible.

(c) If $Q\neq0$, then $Y=-\bH_d/\bG_d$ is a root of $Q$ viewed in
$F(X)[Y]$, so $\bG_dY+\bH_d$ divides $Q$ in $F(X)[Y]$.  By (b) the
polynomial $\bG_dY+\bH_d\in F[X][Y]$ is primitive, so by Gauss's lemma it
divides $Q$ in $F[X,Y]$: $Q=(\bG_dY+\bH_d)S$ with $S\neq0$.  Viewing both
factors as polynomials in $X$ over the domain $F[Y]$, we get
$\deg_XQ=\deg_X(\bG_dY+\bH_d)+\deg_XS\ge b_d$, a contradiction.
\end{proof}

\section{Proof of Theorem~\ref{thm:main}}\label{sec:main}

\subsection{Rewriting monomials}

\begin{lemma}\label{lem:monomial}
Let $i,j,k\ge0$ and write $i+k=(q-1)c+b$ with $c\ge0$ and $0\le b\le q-2$.
Then, in $A((u))$,
\begin{equation}\label{eq:monomial}
  E^ig^jh^k=(-1)^c\,h^b\,g^e\,x^c\,y^i,\qquad e=j-i+(q+1)c .
\end{equation}
If $2i+(q-1)j+(q+1)k=w$, then $(q-1)e+(q+1)b=w$ and
$c\le\lfloor w/(2(q-1))\rfloor$.  The triple $(i,j,k)$ is determined by $w$,
$b$, $c$ and $i$.
\end{lemma}

\begin{proof}
By \eqref{eq:xy}, $E=yh/g$ and $h^{q-1}=-xg^{q+1}$.  Hence
$E^ig^jh^k=y^ig^{j-i}h^{i+k}=y^ig^{j-i}h^b(h^{q-1})^c$, which is
\eqref{eq:monomial}; the series $g$ is a unit, so negative powers of $g$
are allowed.  Substituting $k=(q-1)c+b-i$ and $j=e+i-(q+1)c$ into the
weight gives $(q-1)e+(q+1)b$.  Since $q+1\ge2$ and $j\ge0$, the weight is at
least $2(i+k)\ge2(q-1)c$.  Finally $b$, $c$, $i$ determine $k$, and then $w$
determines $j$.
\end{proof}

\subsection{The bound for a single type}
For $w\ge1$ put
\[
  R=R(w)=\left\lfloor\frac{w}{2(q-1)}\right\rfloor ,
\]
and let $d=d(w)\ge2$ be the least integer with $b_d>R$; it exists by
Lemma~\ref{lem:ab}(b).  If $d\ge3$, Lemma~\ref{lem:ab}(b) and the
minimality of $d$ give $q^{d-3}\le b_{d-1}\le R<b_d<q^{d-1}$, so
$d=\log_q w+O(1)$.

\begin{proposition}\label{prop:type}
Let $w\ge1$, $\ell\ge0$ and $0\le b\le q-2$.  Let $P\in\Ci[X_1,X_2,X_3]$
be nonzero, isobaric of weight $w$, of type $b$, with $\deg_{X_1}P\le\ell$.
Then $f=P(E,g,h)$ is nonzero and
\[
  \nu_\infty(f)\le b+(q-1)\bigl(R+\ell\,b_d\bigr),
  \qquad R=R(w),\ d=d(w).
\]
\end{proposition}

\begin{proof}
Write $P=\sum \alpha_{ijk}X_1^iX_2^jX_3^k$.  All its monomials have the same $b$,
hence, by Lemma~\ref{lem:monomial}, the same $e=(w-(q+1)b)/(q-1)$.  So
\[
  f=h^b g^e\,Q(x,y),\qquad
  Q=\sum \alpha_{ijk}(-1)^cX^cY^i\in\Ci[X,Y],
\]
and $Q\neq0$, because distinct monomials of $P$ give distinct pairs $(c,i)$
(Lemma~\ref{lem:monomial}).  Moreover $\deg_YQ\le\ell$ and $\deg_XQ\le R$.
Since $\nu(h)=1$ and $g$ is a unit, $\nu(f)=b+\nu(Q(x,y))$.  It therefore
suffices to show that
\begin{equation}\label{eq:claimQ}
  \nu\bigl(Q(x,y)\bigr)\le(q-1)(R+\ell b_d)
\end{equation}
for every nonzero $Q\in\Ci[X,Y]$ with $\deg_XQ\le R$ and $\deg_YQ\le\ell$;
this also shows $Q(x,y)\neq0$, hence $f\neq0$.

The series $x^cy^i$ ($0\le c\le R$, $0\le i\le\ell$) lie in $A[[u]]$.  By
Lemma~\ref{lem:lift}, applied with a monic irreducible $\p$ of degree $d$,
it suffices to prove \eqref{eq:claimQ} for every nonzero $Q\in F[X,Y]$ with
these degree bounds, with $x,y$ replaced by $\bx,\by$.  By
Proposition~\ref{prop:rational},
\[
  \bG_d(\bx)^\ell\,Q(\bx,\by)=N(\bx),\qquad
  N(X)=\sum_{i=0}^{\ell}Q_i(X)\,\bigl(-\bH_d(X)\bigr)^i\,\bG_d(X)^{\ell-i}
  \in F[X],
\]
where $Q=\sum_iQ_i(X)Y^i$.  By Lemma~\ref{lem:contF}(a),
$\deg N\le R+\ell b_d$.  In $F(X)$ we have
$N=\bG_d^{\,\ell}\,Q(X,-\bH_d/\bG_d)$, and $\deg_XQ\le R<b_d$, so $N\neq0$
by Lemma~\ref{lem:contF}(c).  Write $N=\sum_mn_mX^m$ and let $m_0$ be the
least $m$ with $n_m\neq0$.  The terms $n_m\bx^{\,m}$ have the distinct
valuations $(q-1)m$, so
$\nu(N(\bx))=(q-1)m_0\le(q-1)\deg N$.  Since $\bG_d(\bx)$ is a unit,
$\nu(Q(\bx,\by))=\nu(N(\bx))\le(q-1)(R+\ell b_d)$.
\end{proof}

Depth enters this bound only through the factor $\ell$ in front of $b_d$,
which comes from clearing the denominator $\bG_d^{\,\ell}$ once.

\subsection{Conclusion}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $f=P(E,g,h)$ with $P\neq0$ isobaric of weight $w\ge1$ and
$\deg_{X_1}P=\ell$.  Then $2\ell\le w$.  Write $P=\sum_{b=0}^{q-2}P_b$,
where $P_b$ collects the monomials of type $b$, and put
$f_b=P_b(E,g,h)$.  By \eqref{eq:typesupport}, $f_b$ has its $u$-exponents
in the class $b\bmod(q-1)$, so the supports of the $f_b$ are disjoint and
\[
  \nu(f)=\min_{b}\nu(f_b).
\]
(For $q=2$ there is only $b=0$ and $f=f_0$.)  Choose $b$ with $P_b\neq0$.
Then $\deg_{X_1}P_b\le\ell$, and Proposition~\ref{prop:type} gives
$f_b\neq0$, hence $f\ne0$, and
\[
  \nu(f)\le\nu(f_b)\le b+(q-1)(R+\ell b_d).
\]
If $d\ge3$, minimality of $d$ gives $b_{d-1}\le R$, and
Lemma~\ref{lem:ab}(c) gives $b_d\le qR+1$; if $d=2$, then $b_d=1\le qR+1$.
Using $b\le q-2$ and $(q-1)R\le w/2$, we get
\[
  \nu(f)\le(q-2)+(q-1)R+(q-1)\ell(qR+1)
  \le(q-2)+\frac w2+(q-1)\ell+\frac{q\ell w}{2}.
\]
Since $\ell\le w/2$, we have $w-\ell\ge w/2$, so
$(2q-1)(\ell+1)(w-\ell)\ge(2q-1)(\ell+1)w/2$, and
\[
  (2q-1)(\ell+1)\frac w2-\Bigl((q-2)+\frac w2+(q-1)\ell+\frac{q\ell w}{2}\Bigr)
  =(q-1)\,\ell\Bigl(\frac w2-1\Bigr)+(q-1)w-(q-2).
\]
If $\ell\ge1$ then $w\ge2$, and the right side is at least
$2(q-1)-(q-2)=q>0$.  If $\ell=0$ it equals $(q-1)w-(q-2)\ge1$.  In both
cases $\nu(f)\le(2q-1)(\ell+1)(w-\ell)$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:BP}]
For $\ell\ge1$, $\ell+1\le2\ell$, and Theorem~\ref{thm:main} gives
$\nu_\infty(f)\le2(2q-1)\ell(w-\ell)$.  By \S\ref{sec:prelim}, every
quasi-modular form of weight $w$ and depth $\ell$ in the sense of
\cite{BP11} is of the form considered in Theorem~\ref{thm:main}.
\end{proof}

\section{Proof of Theorem~\ref{thm:U}}\label{sec:U}

Throughout this section $D\ge1$, $d\ge2$ is the least integer with
$b_d>D$, $\p$ is a monic irreducible polynomial of degree $d$, $F$ is an
algebraic closure of $A/\p$, and bars denote reduction modulo $\p$ as in
\S\ref{sec:cont}.  By Lemma~\ref{lem:ab},
\begin{equation}\label{eq:dD}
  D+1\le b_d\le qD+1,\qquad (q+1)b_d\le a_d\le(q+1)b_d+1 .
\end{equation}
Here $d\ge3$, since $b_2=1\le D$, and as in \S\ref{sec:main}
$q^{d-3}\le D<q^{d-1}$, so $d=\log_q D+O(1)$.
Since $d\ge2$, we have $\p\nmid\theta$ and $\p\nmid[1]$, so $\bth\neq0$
and $\overline{[1]}\neq0$.

\subsection{Injectivity modulo \texorpdfstring{$\p$}{p}}

\begin{lemma}\label{lem:inj}
The map $F[X_1,X_2,X_3]_{\le D}\to F[[u]]$, $P\mapsto P(\bE,\bg,\bh)$, on
polynomials of total degree at most $D$, is injective.
\end{lemma}

\begin{proof}
The series $\bx$ has valuation $q-1>0$, so it is transcendental over $F$,
and $F(\bx)\cong F(X)$.  First,
\begin{equation}\label{eq:degg}
  [F(\bx,\bg):F(\bx)]=a_d .
\end{equation}
Indeed, $\bg$ is a root of $Z^{a_d}-1/\bG_d(\bx)$ by
Proposition~\ref{prop:rational}.  By Lemma~\ref{lem:contF}, $\bG_d$ has a
simple root $\xi\in F$; let $v$ be the corresponding normalized valuation
of $F(\bx)$, so $v(1/\bG_d(\bx))=-1$.  If $\omega$ is a normalized
valuation of $F(\bx,\bg)$ above $v$, with ramification index $r$, then
$a_d\,\omega(\bg)=-r$, so $a_d\mid r$ and
$[F(\bx,\bg):F(\bx)]\ge r\ge a_d$.  The reverse inequality is clear.

Now let $P\in F[X_1,X_2,X_3]$ have total degree at most $D$ and satisfy
$P(\bE,\bg,\bh)=0$.  Write $P=\sum_bP_b$ by type, as in the proof of
Theorem~\ref{thm:main}.  The reductions of \eqref{eq:types} show that
$P_b(\bE,\bg,\bh)\in u^bF((u^{q-1}))$, so each
$P_b(\bE,\bg,\bh)$ vanishes.  Fix $b$.  Reducing
Lemma~\ref{lem:monomial}, each monomial $X_1^iX_2^jX_3^k$ of $P_b$ gives
$\pm\bh^b\bg^e\bx^c\by^i$, with
\[
  e=j-i+(q+1)c\ \ge\ j+2c-b\ \ge\ -(q-2),
  \qquad
  e\le j+k+\frac{2(i+k)}{q-1}\le D+\frac{2D}{q-1},
\]
using $i\le i+k=(q-1)c+b$ for the lower bound and $(q-1)c\le i+k$ for the
upper bound, and $c\le D/(q-1)\le D$.  Collecting terms,
$P_b(\bE,\bg,\bh)=\bh^b\sum_e\bg^{\,e}Q_e(\bx,\by)$ with
$Q_e\in F[X,Y]$ and $\deg_XQ_e\le D$.  The number of admissible values of
$e$ is at most
\[
  \frac{(q+1)D}{q-1}+q-1\ \le\ (q+1)(D+1)-2\ <\ a_d ,
\]
by \eqref{eq:dD}.  By Proposition~\ref{prop:rational} each
$Q_e(\bx,\by)=Q_e(\bx,-\bH_d(\bx)/\bG_d(\bx))$ lies in $F(\bx)$.  By
\eqref{eq:degg}, the powers $\bg^{\,e}$, $e$ in an interval of fewer than
$a_d$ consecutive integers, are linearly independent over $F(\bx)$.  Hence
$Q_e(\bx,-\bH_d(\bx)/\bG_d(\bx))=0$ for every $e$, so
$Q_e(X,-\bH_d/\bG_d)=0$ in $F(X)$, and Lemma~\ref{lem:contF}(c), with
$\deg_XQ_e\le D<b_d$, gives $Q_e=0$.  Since $(i,j,k)$ is determined by
$(b,e,c,i)$ (Lemma~\ref{lem:monomial}, applied to each monomial with its own
weight $(q-1)e+(q+1)b$; explicitly, $k=(q-1)c+b-i$ and $j=e+i-(q+1)c$), the
coefficients of $P_b$ are, up
to sign, the coefficients of the $Q_e$.  So $P_b=0$ for every $b$, and
$P=0$.
\end{proof}

\subsection{The reduced function field and its heights}
Let
\[
  K=F(\bE,\bg,\bh)\subset F((u)).
\]
Since $\bE=\by\bh/\bg$ and $\by\in F(\bx)$, we have $K=F(\bx,\bg,\bh)$, and
since $\bh^{\,q-1}=-\bx\bg^{\,q+1}$,
\begin{equation}\label{eq:degK}
  [K:F(\bx)]\le(q-1)a_d .
\end{equation}
So $K$ is a function field of one variable over the algebraically closed
field $F$, which is its full constant field.  The $u$-adic valuation $\nu$
restricts to a discrete valuation of $K$ that is trivial on $F$; its value
group is $\mathbb{Z}$ because $\nu(\bh)=1$, and its residue field is $F$.
So $\nu|_K$ is the normalized valuation of a place of $K$ of degree one.

\smallskip\noindent\emph{Heights.}
For a function field $B$ of one variable over $F$ and a finite family
$\eta=(\eta_m)$ of elements of $B$, put
\[
  H_B(\eta)=\sum_{P}\max\bigl(0,-\min_m v_P(\eta_m)\bigr),
\]
the sum over the places $P$ of $B$, with $v_P$ normalized; all places have
degree one.  For a single element this is the degree of its pole divisor.
We use the following standard facts \cite[Ch.~1, Ch.~3]{Sti09}, all
consequences of the fundamental equality:
\begin{itemize}[leftmargin=2.5em]
\item[(F)] if $B'/B$ is a finite extension, separable or not, of function
  fields of one variable over $F$, and $P$ is a place of $B$, then $P$ has
  finitely many places $P'$ of $B'$ above it, and
  $\sum_{P'\mid P}e(P'\mid P)=[B':B]$.
\end{itemize}
For completeness we recall the proof of (F).  Let $\mathcal O_P$ be the
valuation ring of $P$, choose $\eta\in\mathcal O_P\setminus F$, and let $R'$
be the integral closure of $F[\eta]$ in $B$.  As $\eta\notin F$ is transcendental over $F$, $B$ is a finite extension of $F(\eta)$.  Since $F[\eta]$ is of finite
type over a field, it is a Nagata ring, so $R'$ is a finite
$F[\eta]$-module, and $R'$ is itself a Nagata ring
\cite[Prop.~10.162.16, Tag~0335]{Stacks}, \cite[Def.~10.162.1,
Tag~032R]{Stacks}; it is a Dedekind domain contained in $\mathcal O_P$.
Since the residue field of $P$ is $F$, there is $c\in F$ with
$\eta-c\in\mathfrak m_P$, so $\mathfrak m=\mathfrak m_P\cap R'$ is a nonzero
maximal ideal of $R'$.  The localization $R'_{\mathfrak m}$ is a discrete
valuation ring of $B$ contained in $\mathcal O_P\ne B$, hence equal to
$\mathcal O_P$, which is therefore a Nagata ring
\cite[Lemma~10.162.6, Tag~032U]{Stacks}.  Hence the integral closure
$\mathcal O'$ of $\mathcal O_P$ in $B'$ is a finite $\mathcal O_P$-module.
It is a Dedekind domain with finitely many maximal ideals.  The valuation
ring of a place $P'$ of $B'$ above $P$ contains $\mathcal O_P$, hence
$\mathcal O'$, so it is the localization of $\mathcal O'$ at
$\mathfrak m_{P'}\cap\mathcal O'$; conversely each such localization is the
valuation ring of a place above $P$.  All residue fields are $F$.  Then
\cite[Lemma~10.121.8, Tag~02MJ]{Stacks}, which assumes no separability,
applied to $\mathcal O_P\subset\mathcal O'$ and to a uniformizer $\pi$ of
$P$, whose norm from $B'$ to $B$ is $\pi^{[B':B]}$, gives
$[B':B]=\sum_{P'\mid P}e(P'\mid P)$.

For $\eta\in B\setminus F$, (F) applied to $B/F(\eta)$ at the zero and at
the pole of $\eta$, both places of degree one of $F(\eta)$ at which $\eta$
has valuation $1$ and $-1$, gives
\begin{equation*}\tag{D}\label{eq:degdiv}
  H_B(\eta)=\deg(\eta)_\infty=\deg(\eta)_0=[B:F(\eta)]\ge1 ;
\end{equation*}
indeed, $\eta$ has a zero (respectively a pole) exactly at the places of $B$
above the zero (respectively the pole) of $\eta$ in $F(\eta)$, and there its
valuation is $e(P\mid0)$ (respectively $-e(P\mid\infty)$).  In particular
$\sum_Pv_P(\eta)=0$ for every $\eta\in B^\times$.
\begin{enumerate}[label=(H\arabic*)]
\item $H_B(\eta)=0$ for $\eta\in F$ and $H_B(\eta)>0$ for $\eta\notin F$;
  $H_B(\eta^{-1})=H_B(\eta)$ for $\eta\neq0$, by \eqref{eq:degdiv};
  $H_B(\eta\eta')\le H_B(\eta)+H_B(\eta')$,
  $H_B(\eta+\eta')\le H_B(\eta)+H_B(\eta')$, $H_B(\eta^n)=nH_B(\eta)$
  for $n\ge0$, and $H_B(G(\eta))\le nH_B(\eta)$ for $G\in F[X]$ of degree
  at most $n$; the inequalities hold place by place.
\item If $B'/B$ is finite, then $H_{B'}(\eta)=[B':B]\,H_B(\eta)$ for every
  family $\eta$ in $B$, because $v_{P'}=e(P'\mid P)\,v_P$ on $B$ and by (F).
\item If $P_0$ is a place of $B$, then $-H_B(\eta)\le v_{P_0}(\eta)\le
  H_B(\eta)$ for $\eta\in B^\times$, since $\deg P_0=1$ and by
  \eqref{eq:degdiv}.
\item An $F$-isomorphism $B\to B_1$ of function fields carries places to
  places and preserves $H$.
\item For a place $P$ of $B$, the Gauss valuation
  $v_P(\sum_m\eta_mZ^m)=\min_mv_P(\eta_m)$ on $B[Z]$ is multiplicative
  (Gauss's lemma: after scaling by powers of a uniformizer we may assume
  $v_P(S)=v_P(S')=0$; then $S$, $S'$ have nonzero images in the domain
  $F[Z]$, hence so does $SS'$).  For nonzero $S\in B[Z]$ put
  $\hgt_B(S)=-\sum_Pv_P(S)$, a finite sum.  Then
  $\hgt_B(SS')=\hgt_B(S)+\hgt_B(S')$,
  $\hgt_B(\eta S)=\hgt_B(S)$ for $\eta\in B^\times$ (as
  $\sum_Pv_P(\eta)=0$), $\hgt_B(S)\le H_B(S)$,
  where $H_B(S)$ is $H_B$ of the coefficient family, with equality if $S$
  is monic (then $v_P(S)\le0$ for every $P$), and
  $\hgt_{B'}(S)=[B':B]\hgt_B(S)$ for finite $B'/B$, by (F).
\end{enumerate}
For $\alpha$ algebraic over $K$ put $h_K(\alpha)=H_B(\alpha)/[B:K]$ for any
finite extension $B$ of $K$ containing $\alpha$; by (H2) this does not
depend on $B$.

\begin{lemma}\label{lem:heights}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item $H_K(\bx)\le(q-1)a_d$, $H_K(\bg)\le(q-1)b_d$, $H_K(\bh)\le2a_d$, and
  $H_K(\bE)\le2(q-1)a_db_d+2a_d+(q-1)b_d$.
\item $H_K(\bE)+H_K(\bg)+H_K(\bh)\le c'_q\,D^2$, where
  $c'_q=2(q+1)(q+2)(q^2+2)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The element $\bx$ is transcendental over $F$ (proof of Lemma~\ref{lem:inj}).  In $F(\bx)$ it has a single pole, which is simple, so
$H_{F(\bx)}(\bx)=1$ and, by (H2) and \eqref{eq:degK},
$H_K(\bx)=[K:F(\bx)]\le(q-1)a_d$; this is also \eqref{eq:degdiv}.
By Proposition~\ref{prop:rational} and (H1),
$a_dH_K(\bg)=H_K(\bg^{\,a_d})=H_K(\bG_d(\bx))\le b_dH_K(\bx)$, so
$H_K(\bg)\le(q-1)b_d$.  Next
$(q-1)H_K(\bh)=H_K(\bx\bg^{\,q+1})\le(q-1)a_d+(q+1)(q-1)b_d$, so
$H_K(\bh)\le a_d+(q+1)b_d\le2a_d$.  From $\by=-\bH_d(\bx)/\bG_d(\bx)$ we
get $H_K(\by)\le2b_dH_K(\bx)\le2(q-1)a_db_d$, and
$H_K(\bE)=H_K(\by\bh/\bg)\le H_K(\by)+H_K(\bh)+H_K(\bg)$.

(b) By (a) and $(q-1)b_d\le a_d$, the sum is at most
$2(q-1)a_db_d+6a_d$.  By \eqref{eq:dD} and $D\ge1$, $b_d\le(q+1)D$ and
$a_d\le(q+2)b_d\le(q+1)(q+2)D$.  Hence the sum is at most
$2(q-1)(q+1)^2(q+2)D^2+6(q+1)(q+2)D\le2(q+1)(q+2)(q^2+2)D^2$.
\end{proof}

\subsection{The degree-\texorpdfstring{$\theta$}{theta} correspondence}
Let $\sigma_A$ be the continuous endomorphism of $A((u))$ over $A$ with
\[
  \sigma_A(u)=\frac{1}{C_\theta(u^{-1})}=\frac{u^q}{1+\theta u^{q-1}} ,
\]
and let $\sigma$ be the analogous endomorphism of $F((u))$, with $\bth$ in
place of $\theta$.  Both multiply the $u$-adic valuation by $q$; in
particular they are injective.  Since $u(\theta z)=1/\eC(\pit\theta z)=
1/C_\theta(\eC(\pit z))=1/C_\theta(1/u(z))$, the $u$-expansion of
$f(\theta z)$ is $\sigma_A$ applied to the $u$-expansion of $f$.  With
$\Gamma=u^{-1}$ we have
\begin{equation}\label{eq:sigmaGamma}
  \sigma(\Gamma)=\Gamma^q+\bth\,\Gamma=C_{\bth}(\Gamma),
  \qquad C_{\bth}(Z)=\bth Z+Z^q .
\end{equation}
Put $K^*=\sigma(K)=F(\sigma\bE,\sigma\bg,\sigma\bh)$ and let $L=KK^*$ be
the compositum in $F((u))$.

\begin{lemma}\label{lem:corr}
$[L:K]=[L:K^*]\le q^2-1$.
\end{lemma}

\begin{proof}
\emph{The isogeny.}  Fix $z\in\Omega$ and put $\Lambda=\Lambda_z$,
$\Lambda'=\Lambda_{\theta z}$.  Then $\theta\Lambda\subset\Lambda'\subset\Lambda$
and $\Lambda/\Lambda'\cong A/\theta A\cong\Fq$.  Recall that
$e_\Lambda(x)=x\prod_{0\ne\lambda\in\Lambda}(1-x/\lambda)$ is entire, surjective
and $\Fq$-linear, with simple zeros exactly at $\Lambda$, and that
$e_\Lambda(ax)=\phi^{\Lambda}_a(e_\Lambda(x))$ for $a\in A$, where
$\phi^\Lambda$ is the Drinfeld module attached to $\Lambda$, so that
$\phi^{(z)}=\phi^{\Lambda_z}$ \cite[(2.1)--(2.3)]{Gek88}.  Choose
$v\in\Lambda\setminus\Lambda'$ and put $\mu=e_{\Lambda'}(v)\neq0$.  For
$c\in\Fq^\times$, $\Fq$-linearity gives
$c\mu-e_{\Lambda'}(x)=e_{\Lambda'}(cv-x)$, and dividing the product formulas
for $e_{\Lambda'}(cv-x)$ and $e_{\Lambda'}(cv)$ gives
\[
  1-\frac{e_{\Lambda'}(x)}{c\mu}=\prod_{\lambda'\in\Lambda'}
  \Bigl(1-\frac{x}{cv+\lambda'}\Bigr).
\]
Since $\Lambda$ is the disjoint union of the cosets $cv+\Lambda'$
($c\in\Fq$), regrouping the product for $e_\Lambda$ gives
\[
  e_{\Lambda}(x)=e_{\Lambda'}(x)\prod_{c\in\Fq^\times}
  \Bigl(1-\frac{e_{\Lambda'}(x)}{c\mu}\Bigr)=\Pi\bigl(e_{\Lambda'}(x)\bigr),
  \qquad \Pi=1+\beta\tau,\quad \beta=-\mu^{1-q},
\]
because $\prod_{c\in\Fq^\times}(1-Y/c)=1-Y^{q-1}$.  So $\Pi$ is
$\Fq$-linear of degree $q$ and derivative $1$, with kernel
$\Fq\mu=e_{\Lambda'}(\Lambda)$.  Hence
$\phi^{(z)}_\theta(\Pi(e_{\Lambda'}(x)))=e_\Lambda(\theta x)
=\Pi(e_{\Lambda'}(\theta x))=\Pi(\phi^{(\theta z)}_\theta(e_{\Lambda'}(x)))$,
and since $e_{\Lambda'}$ is surjective,
$\phi^{(z)}_\theta\Pi=\Pi\phi^{(\theta z)}_\theta$ in $\Ci\{\tau\}$.  Division
on the right by $\Pi$, whose leading coefficient $\beta$ is nonzero, gives
$\phi^{(\theta z)}_\theta=Q\Pi+r$ with $Q\in\Ci\{\tau\}$ and $r\in\Ci$.  Since
$\phi^{(\theta z)}_\theta(\mu)=e_{\Lambda'}(\theta v)=0$ (as $\theta v\in\Lambda'$),
evaluation at $\mu$ gives $r=0$; comparing $\tau$-degrees and constant
terms, $Q=\theta+\gamma\tau$ for some $\gamma=\gamma(z)\in\Ci$.  So
$\phi^{(\theta z)}_\theta=(\theta+\gamma\tau)\Pi$, and cancelling $\Pi$ on the
right, which is allowed because $\Ci\{\tau\}$ has no zero divisors,
gives $\phi^{(z)}_\theta=\Pi(\theta+\gamma\tau)$.
Comparing coefficients,
\begin{equation}\label{eq:isog}
  g=\gamma+\theta^q\beta,\quad \Delta=\beta\gamma^q,\qquad
  g(\theta z)=\gamma+\theta\beta,\quad \Delta(\theta z)=\gamma\beta^q .
\end{equation}
Thus $\beta=(g-g(\theta z))/[1]$ and $\gamma=g-\theta^q\beta$ have
$u$-expansions in $A[1/[1]][[u]]$, namely $(g-\sigma_Ag)/[1]$ and
$g-\theta^q\beta$, and \eqref{eq:isog} holds as an identity of
$u$-expansions: both sides of each identity are functions on $\Omega$
given, for $|u(z)|$ small, by convergent power series in $u(z)$, and a power
series vanishing on a punctured disc around $0$ is zero.  Since $\p\nmid[1]$, it reduces modulo $\p$:
\begin{equation}\label{eq:isogbar}
  \bg=\bar\gamma+\bth^{\,q}\bar\beta,\quad \overline{\Delta}=\bar\beta\bar\gamma^{\,q},
  \qquad \sigma\bg=\bar\gamma+\bth\bar\beta,\quad
  \sigma\overline{\Delta}=\bar\gamma\bar\beta^{\,q},
\end{equation}
with $\bar\beta,\bar\gamma\in F[[u]]$ both nonzero, since
$\overline\Delta=-\bh^{\,q-1}\neq0$.

\emph{The bound.}  By \eqref{eq:isogbar}, $\bar\beta=(\bg-\sigma\bg)/\overline{[1]}\in L$, and
$\overline\Delta=\bar\beta(\bg-\bth^{\,q}\bar\beta)^q
=\bar\beta\bg^{\,q}-\bth^{\,q^2}\bar\beta^{\,q+1}$, so
$[K(\bar\beta):K]\le q+1$.  The elements $\bar\gamma$, $\sigma\bg$,
$\sigma\overline\Delta$ and $\sigma\bx=\sigma\overline\Delta/(\sigma\bg)^{q+1}$
lie in $K(\bar\beta)$.  Applying $\sigma$ to
Proposition~\ref{prop:rational} gives
$\sigma\by=-\bH_d(\sigma\bx)/\bG_d(\sigma\bx)\in K(\bar\beta)$.  Finally
$(\sigma\bh)^{q-1}=-\sigma\overline\Delta$ and
$\sigma\bE=\sigma\by\,\sigma\bh/\sigma\bg$.  Hence
$K^*\subset K(\bar\beta,\sigma\bh)\subset L$, so
$L=K(\bar\beta,\sigma\bh)$ and $[L:K]\le(q+1)(q-1)$.

\emph{Equality of degrees.}  Put $s_0=\bar\gamma/\bar\beta\in L$, and
$j=1/\bx=\bg^{\,q+1}/\overline\Delta\in K$, $j^*=\sigma j\in K^*$.  By
\eqref{eq:isogbar},
\[
  j=\frac{(s_0+\bth^{\,q})^{q+1}}{s_0^{\,q}},\qquad
  j^*=\frac{(s_0+\bth)^{q+1}}{s_0}.
\]
Since $j\notin F$, also $s_0\notin F$.  Both rational functions have
coprime numerator and denominator, because $\bth\neq0$, and degree $q+1$.
For coprime $N,G\in F[S]$ with $\varphi=N/G$ nonconstant, the polynomial
$N(Z)-\varphi G(Z)$ is irreducible over $F(\varphi)$: it is primitive and of
degree one in $\varphi$ over $F[Z]$, and Gauss's lemma applies.  Hence
$[F(s_0):F(j)]=[F(s_0):F(j^*)]=q+1$, and
$[L:F(j)]=(q+1)[L:F(s_0)]=[L:F(j^*)]$.  Since $\sigma:K\to K^*$ is an
$F$-isomorphism with $\sigma j=j^*$, also $[K:F(j)]=[K^*:F(j^*)]$.
Dividing, $[L:K]=[L:K^*]$.
\end{proof}

\begin{lemma}\label{lem:roots}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item If $S\in K[Z]$ is monic irreducible of degree $n$ and $\alpha$ is a
  root of $S$, then $h_K(\alpha)=\hgt_K(S)/n$.  The same holds with $K^*$ in
  place of $K$.
\item For $\alpha$ algebraic over $L$, $h_K(\alpha)=h_{K^*}(\alpha)$.
\item For $\alpha$ algebraic over $K$,
  $h_K(\bth\alpha+\alpha^q)=q\,h_K(\alpha)$.
\item For $S\in K[Z]$ monic irreducible, $\sigma S\in K^*[Z]$ is monic
  irreducible of the same degree, and $\hgt_{K^*}(\sigma S)=\hgt_K(S)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $B$ be a splitting field of $S$ over $K$ containing $\alpha$; it is a
normal extension of $K$ (not necessarily separable).
Write $S=\prod_{t=1}^n(Z-\alpha_t)$ in $B[Z]$, the roots listed with
multiplicity.  By (H5), $v_{P'}(S)=\sum_t\min(0,v_{P'}(\alpha_t))$ for every
place $P'$ of $B$, and summing,
$[B:K]\,\hgt_K(S)=\hgt_B(S)=\sum_tH_B(\alpha_t)$.  Every $\alpha_t$ is
$\rho(\alpha)$ for some $\rho\in\mathrm{Aut}(B/K)$, because $B/K$ is normal,
and $H_B\circ\rho=H_B$ by (H4).  So $[B:K]\hgt_K(S)=nH_B(\alpha)$.

(b) For a finite extension $B$ of $L$ containing $\alpha$,
$[B:K]=[B:L][L:K]=[B:L][L:K^*]=[B:K^*]$ by Lemma~\ref{lem:corr}.

(c) At a place where $\alpha$ has a pole of order $m$, the element
$\bth\alpha+\alpha^q$ has a pole of order $qm$; elsewhere it has no pole.

(d) $\sigma$ induces an isomorphism $K[Z]\to K^*[Z]$, which preserves
monic polynomials, degrees and irreducibility.  Since $S$ is monic,
$\hgt_K(S)=H_K(S)$ by (H5), and (H4) gives $H_{K^*}(\sigma S)=H_K(S)$.
\end{proof}

\subsection{The resultant bound}

\begin{proof}[Proof of Theorem~\ref{thm:U}]
If $D=0$, then $P\in\Ci[U]$ is nonzero of degree at most $M$, and
$\ord_{u=0}P(u)\le M$.  Assume $D\ge1$ and keep the notation of this
section.  The series $u^mE^ig^jh^k$ lie in $A[[u]]$, so by
Lemma~\ref{lem:lift} it suffices to prove
\begin{equation}\label{eq:goalF}
  \nu\bigl(P(u,\bE,\bg,\bh)\bigr)\le c_q\,(M+1)\,(c'_qD^3+1),
  \qquad c_q=(q+1)(q^2-1)+2q,
\end{equation}
for every nonzero $P\in F[U,X_1,X_2,X_3]$ with $\deg_UP\le M$ and total
degree at most $D$ in $X_1,X_2,X_3$; this also gives $P(u,E,g,h)\neq0$.
Since $c'_qD^3+1\le(c'_q+1)(D+1)^3$, Theorem~\ref{thm:U} then holds with
$C_q=c_q(c'_q+1)$.

\emph{Step 1.}  Write $P=\sum_{m=0}^MU^mP_m(X_1,X_2,X_3)$ and put
\[
  \mathcal B(Z)=\sum_{m=0}^MZ^{M-m}P_m(\bE,\bg,\bh)\in K[Z].
\]
Some $P_m$ is nonzero, so $\mathcal B\neq0$ by Lemma~\ref{lem:inj}.  We have
$P(u,\bE,\bg,\bh)=u^M\mathcal B(\Gamma)$, so
\begin{equation}\label{eq:nuB}
  \nu\bigl(P(u,\bE,\bg,\bh)\bigr)=M+\nu(\mathcal B(\Gamma)).
\end{equation}
Let $H=H_K(\mathcal B)$ be the height of the coefficient family of
$\mathcal B$.  At each place, the pole order of $P_m(\bE,\bg,\bh)$ is at
most $D$ times the sum of the pole orders of $\bE$, $\bg$, $\bh$, so by
Lemma~\ref{lem:heights}(b)
\begin{equation}\label{eq:H}
  H\le D\bigl(H_K(\bE)+H_K(\bg)+H_K(\bh)\bigr)\le c'_qD^3 .
\end{equation}

\emph{Step 2.}  Factor $\mathcal B=\eta_0\prod_iB_i$ in $K[Z]$, with
$\eta_0\in K^\times$ and $B_i$ monic irreducible of degree $n_i$,
repetitions allowed, and put $H_i=\hgt_K(B_i)=H_K(B_i)$.  By (H5),
\begin{equation}\label{eq:sums}
  \sum_in_i\le M,\qquad \sum_iH_i=\hgt_K(\mathcal B)\le H,\qquad
  H_K(\eta_0)\le H ,
\end{equation}
the last because $\eta_0$, the leading coefficient of $\mathcal B$ (the
$B_i$ being monic), is one of the $P_m(\bE,\bg,\bh)$.  By (H3)
applied to the degree-one place $\nu|_K$, $\nu(\eta_0)\le H$.  Moreover,
since $\nu|_K$ is the valuation of a degree-one place, every coefficient
$\eta$ of $B_i$ satisfies $-\nu(\eta)\le H_K(\eta)\le H_i$, and
$-\nu(\sigma\eta)=-q\,\nu(\eta)\le qH_i$.

\emph{Step 3: factors with $H_i=0$.}  Then the coefficients of $B_i$ have no
poles, so they lie in $F$; as $F$ is algebraically closed and $B_i$ is
irreducible over $K$, $B_i=Z-\lambda$ with $\lambda\in F$, and
$\nu(B_i(\Gamma))=\nu(u^{-1}-\lambda)=-1=-n_i$.

\emph{Step 4: factors with $H_i>0$.}  Put
$Q_i(Z)=(\sigma B_i)(C_{\bth}(Z))$, monic of degree $qn_i$ in
$K^*[Z]\subset L[Z]$.  By \eqref{eq:sigmaGamma},
\begin{equation}\label{eq:Qsigma}
  Q_i(\Gamma)=(\sigma B_i)(\sigma\Gamma)=\sigma\bigl(B_i(\Gamma)\bigr),
  \qquad\text{so}\qquad \nu(Q_i(\Gamma))=q\,\nu(B_i(\Gamma)).
\end{equation}
\emph{Coprimality.}  Suppose $\alpha$, algebraic over $L$, is a root of both
$B_i$ and $Q_i$.  Then $h_K(\alpha)=H_i/n_i$ by Lemma~\ref{lem:roots}(a).
The element $C_{\bth}(\alpha)$ is a root of $\sigma B_i$, which is monic
irreducible over $K^*$ of degree $n_i$ and height $H_i$
(Lemma~\ref{lem:roots}(d)), so by Lemma~\ref{lem:roots}(a),(b),
$h_K(C_{\bth}(\alpha))=h_{K^*}(C_{\bth}(\alpha))=H_i/n_i$.  But
$h_K(C_{\bth}(\alpha))=qH_i/n_i$ by Lemma~\ref{lem:roots}(c).  This forces
$H_i=0$, a contradiction.  Hence $B_i$ and $Q_i$ have no common root, and
their resultant $R_i=\Res(B_i,Q_i)\in L$ is nonzero.

\emph{Height of the resultant.}  $R_i$ is the determinant of the Sylvester
matrix $\mathcal S_i$ of size $(q+1)n_i$, which has $qn_i$ rows of
coefficients of $B_i$ and $n_i$ rows of coefficients of $Q_i$.  Each term of
the determinant is therefore a product of $qn_i$ coefficients of $B_i$ and
$n_i$ coefficients of $Q_i$ (or of zeros).  The coefficients of $Q_i$ are
$F$-linear combinations of those of $\sigma B_i$, since $C_{\bth}$ has
coefficients in $F$.  Hence, at every place of $L$, the pole order of $R_i$
is at most $qn_i$ times the joint pole order of the coefficients of $B_i$
plus $n_i$ times that of $\sigma B_i$.  Summing over the places of $L$ and
using (H2), (H4) and Lemma~\ref{lem:corr},
\begin{equation}\label{eq:HR}
  H_L(R_i)\le qn_i[L:K]H_i+n_i[L:K^*]H_i
  \le(q+1)(q^2-1)\,n_iH_i .
\end{equation}
The valuation $\nu|_L$ has value group $\mathbb Z$ (as $\bh\in L$) and
residue field $F$, so it belongs to a place of $L$ of degree one, and (H3)
gives $\nu(R_i)\le H_L(R_i)$.

\emph{Evaluation at $\Gamma$.}  By Cramer's rule applied to $\mathcal S_i$,
there are $\mathcal A_i,\mathcal C_i\in L[Z]$ with $\deg\mathcal A_i<qn_i$,
$\deg\mathcal C_i<n_i$ and
\[
  R_i=\mathcal A_iB_i+\mathcal C_iQ_i ,
\]
whose coefficients are, up to sign, minors of $\mathcal S_i$ of size
$(q+1)n_i-1$.  Each such minor is a sum of products of at most $qn_i$
coefficients of $B_i$ and at most $n_i$ coefficients of $Q_i$.  By Step~2
every coefficient of $B_i$ has $-\nu\le H_i$; the coefficients of $Q_i$ are
$F$-linear combinations of those of $\sigma B_i$, so by Step~2 they have
$-\nu\le qH_i$.  Hence each minor has $-\nu\le qn_iH_i+n_i\cdot qH_i=2qn_iH_i$.  Since $\nu(\Gamma)=-1$,
\[
  \nu(\mathcal A_i(\Gamma))\ge-2qn_iH_i-(qn_i-1),\qquad
  \nu(\mathcal C_i(\Gamma))\ge-2qn_iH_i-(n_i-1).
\]
Evaluate the identity at $Z=\Gamma$, an $L$-algebra map
$L[Z]\to F((u))$.  If $B_i(\Gamma)=0$, then $Q_i(\Gamma)=0$ by
\eqref{eq:Qsigma}, and $R_i=0$, which is false; so $B_i(\Gamma)\neq0$.  Let
$t=\nu(B_i(\Gamma))$.  If $t\le0$, then \eqref{eq:factor} below holds
trivially, its right side being nonnegative.  If $t>0$, then $qt\ge t$, and by \eqref{eq:Qsigma}
\[
  \nu(R_i)\ge\min\bigl(\nu(\mathcal A_i(\Gamma))+t,\
  \nu(\mathcal C_i(\Gamma))+qt\bigr)\ge t-2qn_iH_i-qn_i .
\]
With $\nu(R_i)\le H_L(R_i)$ and \eqref{eq:HR}, in all cases
\begin{equation}\label{eq:factor}
  \nu(B_i(\Gamma))\le c_q\,n_iH_i+qn_i ,\qquad c_q=(q+1)(q^2-1)+2q .
\end{equation}
By Step 3, \eqref{eq:factor} also holds when $H_i=0$.

\emph{Step 5.}  By \eqref{eq:nuB}, Step 2, \eqref{eq:factor} and
\eqref{eq:sums}, using $n_i\le M$,
\[
  \nu\bigl(P(u,\bE,\bg,\bh)\bigr)
  \le M+H+\sum_i\bigl(c_qn_iH_i+qn_i\bigr)
  \le(q+1)M+H+c_qMH\le c_q(M+1)(H+1),
\]
because $c_q\ge q+1$.  With \eqref{eq:H} this is \eqref{eq:goalF}.
\end{proof}

\section{Related work}\label{sec:related}

Drinfeld quasi-modular forms and their differential structure were
introduced and studied by Bosser and Pellarin \cite{BP08,BP09,BP11}, who
also discussed the analogue, for these forms, of Nesterenko's multiplicity
estimate \cite{Nes96} for polynomials in $e^{2\pi iz}$, $E_2$, $E_4$, $E_6$
\cite[\S1, Remarks about Nesterenko's Theorem]{BP08}.
Bosser proved multiplicity estimates for the pair formed by the parameter
at infinity and the expansion at infinity of the modular invariant $j$,
and for other pairs of functions involving Drinfeld modular forms, among
them $(h,j)$ and any two algebraically independent modular forms
\cite{Bos08}; these do not concern quasi-modular forms.
The conjecture proved here, with depth weighted as $\ell(w-\ell)$, is theirs
\cite[Conjecture~1.1]{BP11}, and they proved it up to the factor
$\max\{1,\log_q(w-\ell)\}$ \cite[Theorem~1.2]{BP11}; Pellarin had earlier
obtained a bound with a factor $\ell^2w\max\{1,\log_q w\}$
\cite[Theorem, (9)]{Pel14v1}, \cite[(2)]{BP11}, and the linear bound
$16q^3(3+2q)^2\ell w$ for $w$ large in terms of $\ell$ \cite[(3), (4)]{Pel14};
Theorem~\ref{thm:main} needs no condition on $w$.
The proof of \cite[Theorem~1.2]{BP11} uses a deformation in an auxiliary
variable, Frobenius twists and a resultant, and the logarithmic factor
arises from degrees in the deformation variable \cite[\S3, (33), (36), (41)]{BP11}.
The argument above uses no deformation.

The arithmetic inputs are Gekeler's: the $A$-integrality of the
$u$-expansions of $E$, $g$, $h$, and the congruence
$g_d\equiv1\pmod{[d]}$ for the normalized Eisenstein series
\cite[Cor.~6.12]{Gek88}, which in his work expresses that the Hasse
invariant of the Tate--Drinfeld module reduces to $1$
\cite[Thm.~11.5]{Gek88}.  It is the Drinfeld counterpart of the classical
congruence $E_{p-1}\equiv1\pmod p$ for primes $p\ge5$
\cite{Ser73,SwD73}, \cite[\S1, Th\'eor\`eme~1]{Ser72}, as Gekeler observes
\cite[Introduction]{Gek88}.  Classically it follows from the von
Staudt--Clausen theorem: the constant term of $E_{p-1}$ is $1$, and for
$n\ge1$ its $n$-th Fourier coefficient is $-2(p-1)\sigma_{p-2}(n)/B_{p-1}$,
which lies in $p\mathbb Z_{(p)}$ because $pB_{p-1}\equiv-1\pmod{p\mathbb Z_{(p)}}$.  The theory of
Drinfeld modular forms modulo a prime, with the $\Theta$-operator and
filtrations, is due to Vincent \cite{Vin10}.
To our knowledge, reduction modulo a prime has not been used before to
prove multiplicity estimates for Drinfeld quasi-modular forms; the
congruence $E\equiv-\partial(g_d)\pmod{\p}$ behind
Proposition~\ref{prop:rational} is Vincent's \cite[Theorem~1.1]{Vin10}.

Over $\mathbb C$, Pellarin \cite[Theorem~2.3]{PN19}, with an appendix by Nebe, studies
extremal quasi-modular forms in the sense of Kaneko and Koike and bounds
the order of vanishing of classical quasi-modular forms of given weight and
depth in terms of the dimension of the space they span, by a Wronskian
method.

\section*{Declaration of generative AI assistance}

The author used Claude (Anthropic) and ChatGPT/Codex (OpenAI) as research and
software-assistance tools for exploratory mathematics, manuscript
organization, citation checking and language editing.  The author reviewed
and approved the final manuscript and accepts full responsibility for its
contents.


\begin{thebibliography}{Stacks}

\bibitem[Bos08]{Bos08}
V.~Bosser,
\newblock Multiplicity estimates for certain pairs of functions involving
Drinfeld modular forms,
\newblock \emph{Acta Arith.} \textbf{134} (2008), no.~1, 31--54.
\newblock doi:10.4064/aa134-1-3.

\bibitem[BP08]{BP08}
V.~Bosser and F.~Pellarin,
\newblock Hyperdifferential properties of Drinfeld quasi-modular forms,
\newblock \emph{Int. Math. Res. Not. IMRN} \textbf{2008}, Art.~ID rnn032, 56~pp.
\newblock Preprint: arXiv:math/0703842.
\newblock Numbering as in arXiv:math/0703842.

\bibitem[BP09]{BP09}
V.~Bosser and F.~Pellarin,
\newblock On certain families of Drinfeld quasi-modular forms,
\newblock \emph{J. Number Theory} \textbf{129} (2009), no.~12, 2952--2990.
\newblock Preprint: arXiv:0902.0164.

\bibitem[BP11]{BP11}
V.~Bosser and F.~Pellarin,
\newblock Drinfeld $A$-quasi-modular forms,
\newblock \emph{S\'eminaires et Congr\`es} \textbf{23}, Soc. Math. France,
Paris, 2011, 63--87.
\newblock Preprint: arXiv:1005.0098.
\newblock Numbering and statements as in arXiv:1005.0098v1.

\bibitem[Gek88]{Gek88}
E.-U. Gekeler,
\newblock On the coefficients of Drinfeld modular forms,
\newblock \emph{Invent. Math.} \textbf{93} (1988), 667--700.
\newblock Numbering as in the published version.

\bibitem[LN97]{LN97}
R.~Lidl and H.~Niederreiter,
\newblock \emph{Finite Fields}, 2nd ed.,
\newblock Encyclopedia of Mathematics and its Applications \textbf{20},
Cambridge University Press, Cambridge, 1997.

\bibitem[Nes96]{Nes96}
Yu.~V. Nesterenko,
\newblock Modular functions and transcendence questions,
\newblock \emph{Mat. Sb.} \textbf{187} (1996), no.~9, 65--96; English
transl., \emph{Sb. Math.} \textbf{187} (1996), no.~9, 1319--1348.

\bibitem[Pel09]{Pel14v1}
F.~Pellarin,
\newblock Estimating the order of vanishing at infinity of Drinfeld
quasi-modular forms,
\newblock preprint, arXiv:0907.4507v1, 2009.

\bibitem[Pel14]{Pel14}
F.~Pellarin,
\newblock Estimating the order of vanishing at infinity of Drinfeld
quasi-modular forms,
\newblock \emph{J. Reine Angew. Math.} \textbf{687} (2014), 1--42.
\newblock Preprint: arXiv:0907.4507v3.
\newblock Theorem and equation numbers refer to the preprint arXiv:0907.4507v3.

\bibitem[PN19]{PN19}
F.~Pellarin,
\newblock On extremal quasi-modular forms after Kaneko and Koike, with an
appendix by G.~Nebe,
\newblock preprint, 2019, arXiv:1910.11668.

\bibitem[Ser72]{Ser72}
J.-P. Serre,
\newblock Congruences et formes modulaires (d'apr\`es H.~P.~F.
Swinnerton-Dyer),
\newblock \emph{S\'eminaire Bourbaki} \textbf{14} (1971/72), Exp.~No.~416,
319--338; Lecture Notes in Math. \textbf{317}, Springer, Berlin, 1973.

\bibitem[Ser73]{Ser73}
J.-P. Serre,
\newblock Formes modulaires et fonctions z\^eta $p$-adiques,
\newblock in \emph{Modular Functions of One Variable III}
(W.~Kuijk and J.-P.~Serre, eds.), Lecture Notes in
Math. \textbf{350}, Springer, Berlin, 1973, 191--268.

\bibitem[Stacks]{Stacks}
The Stacks Project Authors,
\newblock \emph{The Stacks Project},
\newblock stacks.math.columbia.edu, 2026.

\bibitem[Sti09]{Sti09}
H.~Stichtenoth,
\newblock \emph{Algebraic Function Fields and Codes}, 2nd ed.,
\newblock Graduate Texts in Mathematics \textbf{254}, Springer, Berlin, 2009.

\bibitem[SwD73]{SwD73}
H.~P.~F. Swinnerton-Dyer,
\newblock On $\ell$-adic representations and congruences for coefficients
of modular forms,
\newblock in \emph{Modular Functions of One Variable III}
(W.~Kuijk and J.-P.~Serre, eds.), Lecture Notes in
Math. \textbf{350}, Springer, Berlin, 1973, 1--55.

\bibitem[Vin10]{Vin10}
C.~Vincent,
\newblock Drinfeld modular forms modulo $\mathfrak p$,
\newblock \emph{Proc. Amer. Math. Soc.} \textbf{138} (2010), no.~12, 4217--4229.
\newblock doi:10.1090/S0002-9939-2010-10459-8.

\end{thebibliography}
\end{document}